\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=24mm,headheight=15pt,headsep=8mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{xcolor}
\definecolor{ink}{RGB}{28,65,95}
\usepackage[colorlinks=true,linkcolor=black,citecolor=ink,urlcolor=ink,
  pdfauthor={Bi Lun, Bohan Zhao, Weidi Zhao},
  pdftitle={A five-term counterexample to Boris Shapiro's conjecture on real zeros of exponential polynomials}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ii}{\mathrm i}
\newcommand{\e}{\mathrm e}
\newcommand{\len}{\mathcal L}
\newcommand{\finish}{\unskip\nobreak\hfill\(\square\)}
\newtheorem{theorem}{Theorem}
\begin{document}
\thispagestyle{plain}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 2pt}
\begin{center}
{\Large\bfseries A five-term counterexample to Boris Shapiro's\\[3pt]
conjecture on real zeros of exponential polynomials\par}
\vspace{9pt}
{\normalsize Bi Lun\textsuperscript{1}\qquad Bohan Zhao\textsuperscript{2}\qquad Weidi Zhao\textsuperscript{2}\par}
\vspace{3pt}
{\small \textsuperscript{1}Renmin University of China\par
\textsuperscript{2}University of Electronic Science and Technology of China\par}
\vspace{3pt}
{\footnotesize \href{mailto:2024201866@ruc.edu.cn}{\texttt{2024201866@ruc.edu.cn}}\quad
\href{mailto:202612330920@std.uestc.edu.cn}{\texttt{202612330920@std.uestc.edu.cn}}\quad
\href{mailto:2024080906019@std.uestc.edu.cn}{\texttt{2024080906019@std.uestc.edu.cn}}\par}
\end{center}
\begingroup\small\leftskip=1.6em\rightskip=1.6em
\noindent\textbf{Abstract.} Boris Shapiro asked whether the order of a linear differential equation with
constant complex coefficients bounds the number of real zeros of a nonzero
solution when distinct characteristic roots have distinct real parts.
We give a counterexample of order five. For each positive integer $N$,
we obtain exactly $N$ zeros on $[0,\pi/5]$, all simple, by varying only the
imaginary parts of the exponents in a five-term exponential sum.
The construction also shows that the linear dependence on spectral length
in a bound of Novikov and Shapiro is necessary.
\par\endgroup

\section{The question}
For $B>0$ the function $\e^{\ii Bx}-\e^{-\ii Bx}$ vanishes on $(\pi/B)\Z$.
Give the second exponent a nonzero real part $\varepsilon$, however small,
and only the zero at the origin survives. Indeed, taking moduli in
$\e^{\ii Bx}=\e^{(\varepsilon-\ii B)x}$ gives $\e^{\varepsilon x}=1$ for real $x$.

For longer sums we can still compare moduli at the two ends of the real
axis. Let $D=d/dx$ and let $p\in\C[t]$ have degree $k\ge1$. Repeated roots
are allowed, but distinct roots must have distinct real parts. Every
nonzero solution of $p(D)y=0$ has the form
\begin{equation}\label{solution}
 y(x)=\sum_{j=1}^s P_j(x)\e^{\lambda_j x},\qquad
 \sum_{j=1}^s(\deg P_j+1)\le k,
\end{equation}
where the $\lambda_j$ are distinct roots of $p$ and the $P_j$ are nonzero
polynomials. One term dominates at each end. By analyticity, only finitely
many real $x$ satisfy $y(x)=0$ as a complex equality.

Let $M_k$ be the supremum of this count over all such equations and nonzero
solutions. Boris Shapiro~\cite[Problem 1]{BS} asked whether $M_k<\infty$
for each $k$. Fr\"oberg and Shapiro~\cite[Problem 7]{FS} asked the analogous
question for constant $P_j$.

For $k\ge2$ and $s\le2$, gavenren~\cite[Sec.~2]{WS} obtained a bound of
$2k-3$ real zeros, counted with multiplicity. With five terms, even a
fixed interval can contain arbitrarily many simple zeros.

\begin{theorem}\label{main}
There are fixed nonzero rationals $c_j$ and integers $m_j$, $-2\le j\le2$,
such that, for every positive integer $N$, the sum
\[
     f_B(x)=\sum_{j=-2}^{2}c_j\,\e^{(j+\ii m_j B)x},\qquad B=5N,
\]
has exactly $N$ zeros on $[0,\pi/5]$, all simple. The minimal annihilating
polynomial of $f_B$ has degree five. In particular, $M_k=\infty$ for every $k\ge5$.
\end{theorem}

Perturbing an exponent can move even a simple zero off the real axis.
We keep a real oscillating factor intact and use multiplication to
eliminate repeated real parts.

\vfill
\noindent\rule{0.28\linewidth}{0.35pt}\par
{\footnotesize
\noindent\textbf{Formal verification and code.}
The Lean 4.24.0~\cite{Lean} proofs use Mathlib~\cite{Mathlib} and cover
Theorems~\ref{main} and~\ref{count}, the comparison of the two products and the
spectral-length limit. Section~4 uses the strip estimate~\cite{NS} and the recurrence bound~\cite{Sch} as external results.
The source \href{https://github.com/wdzhao826/shapiro-real-zeros/blob/8f4c7e3996d670ae2b6e0b4d2794faac53139101/ShapiroRevised.lean}{\texttt{ShapiroRevised.lean}} and the log \href{https://github.com/wdzhao826/shapiro-real-zeros/blob/8f4c7e3996d670ae2b6e0b4d2794faac53139101/verification/revised.log}{\texttt{verification/revised.log}} are available at
\href{https://github.com/wdzhao826/shapiro-real-zeros/tree/8f4c7e3996d670ae2b6e0b4d2794faac53139101}{\texttt{github.com/wdzhao826/shapiro-real-zeros}}, commit \href{https://github.com/wdzhao826/shapiro-real-zeros/tree/8f4c7e3996d670ae2b6e0b4d2794faac53139101}{\texttt{8f4c7e3996}}.\par
\smallskip
\noindent\textbf{Use of AI.}
The research team selected the problem. OpenAI Codex (GPT-6) developed
the construction and proofs, searched the literature, checked the arguments,
drafted both manuscripts and wrote the Lean code. Python was used to check
the algebra and sample zero counts.\par}

\newpage
\section{How the five terms arise}
Write $X=\e^x$ and $Y=\e^{\ii Bx}$, with $B>0$. The monomial $X^jY^m$
represents an exponential whose exponent has real part $j$. Thus, after
collecting terms, we may use each power of $X$ at most once.

Consider the real factor
\[
     G_c=Y+Y^{-1}-X^{-1}-cX
         =2\cos(Bx)-\e^{-x}-c\,\e^x,\qquad c>0.
\]
If $0<c<1$, then $\e^{-x}+c\,\e^x<2$ on a fixed interval about the origin.
There $G_c$ alternates in sign at successive extrema of the cosine.
The two terms $Y$ and $Y^{-1}$, however, both have $X$-degree zero.

Multiplication by $Y$ turns these terms into $Y^2$ and $1$.
We can cancel the constant by pairing $X$ with $X^{-1}$. Adding $X^{-1}$
to the multiplier also cancels $-X^{-1}Y$. Let us leave the coefficient
of $X$ free and expand the product
\begin{equation}\label{trial}
\begin{aligned}
G_c(Y+X^{-1}+dX)
     &=Y^2 + (1-c-d) + X^{-1}Y^{-1}-X^{-2}\\
     &\quad +X\big((d-c)Y+dY^{-1}\big)-cdX^2 .
\end{aligned}
\end{equation}
The constant must disappear, since $Y^2$ already has $X$-degree zero.
At $X$-degree one, at most one of $Y$ and $Y^{-1}$ may remain. Hence
\[
              c+d=1,\qquad d(d-c)=0.
\]
There are just two choices within this family.

\smallskip
\noindent\textit{Four terms.}
If $d=0$, then $c=1$. The four exponents have distinct real parts,
but now $X^{-1}+X\ge 2$, with equality only at $x=0$. Thus $G_1$
vanishes only at the origin. The multiplier $Y+X^{-1}$ could vanish
only if $X=1$, where $Y=1$. Since $G_1'(0)=0$ and $G_1''(0)=-2(B^2+1)$,
the origin is a double zero of the product.

\smallskip
\noindent\textit{Five terms.}
The other choice is $c=d=1/2$. Put $T(x)=\e^{-x}+\tfrac12\e^x$. Then
\begin{equation}\label{product}
\begin{aligned}
 f_B(x)&=(2\cos(Bx)-T(x))(\e^{\ii Bx}+T(x))\\
       &=\e^{2\ii Bx}+\e^{(-1-\ii B)x}+\tfrac12\e^{(1-\ii B)x}
                    -\e^{-2x}-\tfrac14\e^{2x}.
\end{aligned}
\end{equation}
Now $T(0)=3/2$, and $T(x)\ge\sqrt2$ on $\R$. The second factor never
vanishes there, so the real zeros, with their multiplicities, are precisely
those of $g_B(x)=2\cos(Bx)-T(x)$.

\smallskip
\noindent\textit{Proof of Theorem~\ref{main}.}
By convexity, $T\le3/2$ on $[0,\log 2]$, since equality holds at both ends.
As $\pi/5<\log 2$, setting $B=5N$ fits $N$ half-periods into $[0,\pi/5]$.
At $x_j=j\pi/B$, $0\le j\le N$, the signs of $g_B$ alternate.
On the part of each half-period where the cosine is positive,
\[
                g_B''(x)=-2B^2\cos(Bx)-T(x)<0 .
\]
Starting at the peak and moving towards the adjacent cosine zero, $g_B$
starts positive and ends negative. At any root the derivative in this
direction is at most the negative secant slope from the peak. Thus the root
is unique and simple. The other half contains no root.

The five exponentials are linearly independent by the Vandermonde determinant.
Hence $q(D)f_B=0$ exactly when $q$ vanishes at all five exponents in~\eqref{product}.
For $k>5$ adjoin the roots $3,\ldots,k-3$ to the minimal polynomial.
This proves the assertion for every $k\ge5$.\finish

\smallskip
\noindent This disproves Conjectures 4 and 10 of~\cite{Note}. Theorem 7 there
assumes Schanuel's conjecture and imposes an additional condition on the zeros.
The order-only bound stated in the separate manuscript~\cite[Theorem 2]{NSdraft}
also fails, since every nonzero solution of our equation has finitely many real zeros.

\newpage
\section{Where the zeros accumulate}
All the real zeros of $f_B$ stay in a single bounded interval as $B$ grows.
Indeed, put
\[
 a=\tfrac12\log 2,\qquad h=\log(1+\sqrt2),\qquad I=[a-h,a+h].
\]
Then $T(x)=\sqrt2\cosh(x-a)$, so $I$ is precisely the set on which
$T(x)\le2$. Outside $I$ the cosine cannot reach $T(x)/2$. Inside $I$
each interior peak of the cosine gives two zeros, one on either side.
The only issue in turning this observation into a count on a subinterval
is what happens at its ends.

Write $Z_B(J)$ for the number of distinct real zeros of $f_B$ in $J$
and $Z_B^*(J)$ for the count with multiplicity. For an interval $K$,
let $|K|$ denote its length.

\begin{theorem}\label{count}
For $B>0$ and every real interval $J$, with either choice of endpoints,
\[
  \frac B\pi |J\cap I|-\frac52
  \ \le\ Z_B(J)\ \le\ Z_B^*(J)\
  \le\ \frac B\pi |J\cap I|+\frac52 .
\]
\end{theorem}

\noindent\textit{Proof.}
Set $P=2\pi/B$. Each real zero belongs to exactly one of the intervals
\[
       H_m=(mP-P/4,mP+P/4),\qquad m\in\Z.
\]
On $H_m$ the function $g_B$ is strictly concave with $g_B''<0$, so it has
at most two zeros even with multiplicity. If $mP$ is in the interior of $I$,
then $g_B(mP)>0$ and $g_B$ is negative at both ends of $H_m$.
In this case both zeros are simple. Moreover, every zero $r\in H_m$
satisfies
\begin{equation}\label{distance}
 \cos(Br)=T(r)/2\ge 1/\sqrt2,\qquad |r-mP|\le P/8.
\end{equation}

Assume $J\cap I$ is nonempty, with infimum $u$, supremum $v$ and
length $\ell=v-u$. By~\eqref{distance} every zero counted in $J$ has
its peak in $[u-P/8,v+P/8]$. This interval contains at most
$(\ell+P/4)/P+1$ points of $P\Z$. Each contributes at most two zeros.

Conversely, every peak in $(u+P/8,v-P/8)$ belongs to the interior of
$I$ and supplies two distinct zeros in $(u,v)$. For $\ell>P/4$ there
are at least $(\ell-P/4)/P-1$ such peaks. Doubling these bounds gives
the claim. For $\ell\le P/4$ the lower bound is automatic, and the case
of empty intersection is immediate.\finish

\medskip
In particular,
\begin{equation}\label{density}
 Z_B(\R)=\frac{2h}{\pi}B+O(1),\qquad
 \frac{Z_B(J)}{Z_B(\R)}=\frac{|J\cap I|}{2h}+O(B^{-1})
 \quad(B\to\infty).
\end{equation}
The second estimate is uniform in $J$. Both formulas hold with multiplicity.

The error in Theorem~\ref{count} cannot be reduced below $2$.
Take the last peak $mP$ strictly to the left of $a+h$. For large $B$ it
belongs to the interior of $I$. Its two zeros $r_-<r_+$ tend to $a+h$.
Since $B(r_\pm-mP)\in[-\pi/4,\pi/4]$ and their cosines tend to $1$,
both phases tend to zero. Thus $[r_-,r_+]$ contains two zeros while
$B(r_+-r_-)/\pi\to0$.

\medskip
The real parts of the exponents remain one unit apart as the zeros
become dense in $I$. The imaginary parts span an interval of length $3B$. Can the existing upper bound detect this growth?

\newpage
\section{Which bounds survive?}
\noindent\textit{A bound depending on the spectrum.}
Let $\Lambda$ consist of $k\ge2$ simple characteristic roots with distinct
real parts. Let $\len(\Lambda)$ be the length of a shortest polygonal path
through them and put
$\Theta=(\min_{\lambda\ne\mu}|\Re\lambda-\Re\mu|)^{-1}$,
where $\lambda,\mu\in\Lambda$.
Setting the strip half-width equal to zero in the estimate of Novikov
and Shapiro~\cite[Proposition 14, (7)]{NS} gives the upper bound
\[
   (k-1)^2+\frac{2\log 3}{\pi}(k-1)\len(\Lambda)\Theta
\]
for the number of real zeros, with multiplicity, of any nonzero solution.

For the five exponents $\Lambda_B$ in~\eqref{product}, $\Theta=1$.
Their vertical span gives $\len(\Lambda_B)\ge3B$. The path
\[
 -1-\ii B\ \longrightarrow\ 1-\ii B\ \longrightarrow\ 2\
     \longrightarrow\ -2\ \longrightarrow\ 2\ii B
\]
has length $6+3\sqrt{1+B^2}$. Thus $\len(\Lambda_B)=3B+O(1)$, and
\eqref{density} gives
\[
 \lim_{B\to\infty}\frac{Z_B(\R)}{\len(\Lambda_B)\Theta}
      =\frac{2\log(1+\sqrt2)}{3\pi}.
\]
Even with all five real parts prescribed, the dependence on path length
cannot be replaced by a sublinear bound.

\smallskip
\noindent\textit{Zeros on an arithmetic progression.}
The original question was motivated by recurrence sequences~\cite{FS,Note}.
For any $b\in\R$ and $t>0$, the number of distinct zeros on $b+t\Z$
is bounded by a constant depending only on the order $k$.
Indeed, sampling the solution in~\eqref{solution} gives
\[
 y(b+nt)=\sum_j \e^{\lambda_j b}P_j(b+nt)(\e^{t\lambda_j})^n,\qquad n\in\Z.
\]
If $E$ denotes the forward shift, the $j$th summand is annihilated by
$(E-\e^{t\lambda_j})^{\deg P_j+1}$. The sequence is nonzero by dominance
at $+\infty$. The bases have distinct moduli, so the quotient of two
different bases cannot be a root of unity. Schmidt's corollary for
nondegenerate recurrences~\cite[p.~244]{Sch} now gives the bound,
uniformly in the spacing $t$ and the offset $b$.

\smallskip
\noindent\textit{Lower orders.}
A single exponential never vanishes. In order two, distinct roots allow
at most one cancellation by Section~1, and a repeated root gives a polynomial
factor of degree at most one. The solution $y(x)=x$ of $y''=0$ attains the
bound~\cite[Sec.~4]{WS}. Together with Theorem~\ref{main}, this gives
\[
 M_1=0,\qquad M_2=1,\qquad M_k=\infty\quad(k\ge5).
\]
The four-term calculation in Section~2 concerns only the family~\eqref{trial}.
Our construction leaves the cases $k=3,4$ undecided.

\begingroup\footnotesize\raggedright
\makeatletter
\renewcommand{\section}{\@ifstar{\refsheading}{\refsheading}}
\newcommand{\refsheading}[1]{\par\medskip\noindent{\normalsize\bfseries #1}\par\nobreak}
\makeatother

\endgroup
\end{document}